\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{The value of adaptive information}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={The Value of Adaptive Information in Exact Identification},
  pdfkeywords={adaptive identification, test cover, decision trees, equivalence relations, teaching sets}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{The Value of Adaptive Information\\in Exact Identification}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
How much can earlier replies reduce the cost of identifying an
unknown object? Fix a finite lattice of test equivalences and vary
the available separating tests and their prices. An atom is a minimal
nonidentity relation. Its support consists of the points in its
nonsingleton classes. Suppose each support is a union of classes of
the join of all atoms. We prove that the supremum of the fixed cost
divided by the optimal deterministic worst-case cost, over all menus
and positive prices, is the minimum number of points meeting every
atom support. Pairwise commutation of atoms suffices for the
hypothesis. For positive integer prices we determine the maximum
fixed cost at every positive integer adaptive budget. A second
covering number decides whether any unit-price menu admits a saving.
If so, two queries suffice to exhibit one. We also distinguish
zero-error randomization from averaging over inputs. For a fixed
binary table and a fixed full-support prior, the minimum average
cost equals the fixed cost for all positive prices exactly when
the rows form an affine subspace.
\end{abstract}



\section{Introduction}
There are two boxes. The unknown object is a bit in one of them,
and both the box and the bit must be identified. A test of a specified
box gives the bit if the object is there and reports absence otherwise.
A third test gives the box alone. A fixed design needs both box tests.
At unit prices no single test suffices, so the worst-case cost is two
even with feedback. Now price each box test at two and the location
test at one. An optimal fixed design costs four, while locating the object and
then testing its box costs three. This is optimal since any first box
test can miss, and a location reply still leaves a bit to read.

Why can the same family rule out a saving at unit prices and allow
one when prices differ? More generally, which families admit a
saving for \emph{some} choice of available tests, how large can the
ratio be, and how many adaptive steps are needed to witness it?
The answer depends on where the smallest equivalence relations in
the family can hide a distinction.

\subsection{Model and structural parameters}
Let $X$ be a finite set of at least two objects. A noiseless test
returns a prescribed function of $x\in X$. Its kernel $\theta$ relates
two objects exactly when their replies agree. Relabeling replies
changes no cost, so we regard the test as returning the class
$[x]_\theta$. A \emph{menu} $M$ is a finite set of available tests.
Each has a fixed price $c_\theta>0$. We may discard duplicate kernels,
keeping the cheapest copy. A menu is \emph{separating} if its full
record identifies each object. From now on we consider only separating
menus unless explicitly stated otherwise.

Let $F=F(M,c)$ be the minimum total price of a separating subset,
chosen and paid for in advance. Let $Q=Q(M,c)$ be the minimum,
over correct deterministic decision trees, of the maximum price
paid on any input. A tree can stop as soon as one candidate remains.
We can remove repeated tests and nodes having only one possible
reply, so both minima are attained for separating menus.
Always $Q\le F$. In the opening example this gives $Q=F=2$ at
unit prices and $Q=3<F=4$ under the second pricing scheme.

Order equivalence relations by inclusion. Let $L$ be a sublattice of
$\operatorname{Eq}(X)$ containing equality $0$ and the universal
relation $1$. The meet is intersection. The join is obtained by
taking chains of steps in the constituent relations. A set of tests
is separating precisely when its meet is $0$, with empty meet $1$.
The lattice is a family of \emph{potential} tests. Forming a meet
in a proof does not make it available at the price of one menu item.

Write $\mathcal A$ for the atoms of $L$, the minimal elements above
$0$. For $a\in\mathcal A$ let
\[
  S_a=\{x\in X:|[x]_a|>1\},\qquad \sigma=\bigvee_{a\in\mathcal A}a .
\]
We say $a$ \emph{moves} $x$ on $S_a$ and \emph{fixes} $x$ otherwise.
Define
\begin{align}
 \tau(h)&=\min\{|T|:T\subseteq X,\ T\cap S_a\ne\varnothing
                 \text{ for every atom }a\le h\},\label{eq:tau}\\
 r&=\tau(\sigma),\qquad k=\max_{h\in L,\ h<\sigma}\tau(h).
 \label{eq:rk}
\end{align}
Thus $\tau(0)=0$, $r\ge1$, and $0\le k\le r$. A point moved by
every atom exists exactly when $r=1$. The second parameter counts
how many points can still be needed after a test has separated at
least one atom. Indeed, the atoms left below a test $\theta$ are
exactly those below $\theta\wedge\sigma$.

Call $S_a$ the \emph{support} of $a$. We assume in the main theorem that
\begin{equation}\tag{S}\label{eq:sat}
   S_a\text{ is a union of }\sigma\text{-classes for every atom }a .
\end{equation}
In each $\sigma$-class an atom must either fix all points or move all
points. Thus the reply to $\sigma$ tells us exactly which atoms move
the object. Pairwise commutation of atoms implies \eqref{eq:sat}, and
the converse fails even for a menu admitting a strict saving
(Section~\ref{sec:comm}).

In the opening example the lattice consists of equality, the two
relations merging just the objects in one box, their join and the
universal relation. The two boxes are both the $\sigma$-classes and
the supports of the two atoms. Thus \eqref{eq:sat} holds,
$r=2$ and $k=1$.

\subsection{Main results}
Fix $L$. We vary the separating menu $M\subseteq L$ and assign its
prices independently.

\begin{theorem}[Sharp cost ratios and integer budgets]\label{thm:main}
Assume \eqref{eq:sat}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For positive real prices,
\begin{equation}\label{eq:ratio}
               \sup_{M,c} F/Q=r.
\end{equation}
If $r>1$ the supremum is not attained. Two successive batches of
tests suffice to approach it, even with positive integer prices.
\item For positive integer prices and integer $q\ge1$,
\begin{equation}\label{eq:budget}
 \max_{M,c:\,Q\le q}F=
 \begin{cases}
 q,&r=1\text{ or }q=1,\\
 r(q-1)+\mathbf 1_{\{k=r\}},&r\ge2,\ q\ge2 .
 \end{cases}
\end{equation}
\item With all prices one,
\begin{equation}\label{eq:unit}
 F\le 1+k(Q-1),\qquad \max_{M:\, Q\le2}F=k+1 .
\end{equation}
Consequently $F=Q$ for every unit-price menu exactly when $k\le1$.
\end{enumerate}
\end{theorem}

Thus for arbitrary positive prices every menu has $F=Q$ exactly
when $r=1$. At unit prices, $k$ decides the question. In particular,
the two-box example excludes a unit-price saving for \emph{every}
menu of its lattice, yet its ratio can approach two as prices vary.
Example~\ref{ex:two} gives a lattice with the same $r$ where even
unit prices allow a saving.

The upper bounds use unions of paths and hold without \eqref{eq:sat}.
The hypothesis yields the matching constructions using at
most two tests per input. Section~\ref{sec:examples} gives examples
and a bound from symmetry. Sections~\ref{sec:criteria}
and~\ref{sec:binary} treat other cost criteria and binary tables.
Section~\ref{sec:checks} describes the finite checks.

\subsection{Relation to prior work}
Fixed identification is the minimum test set problem \cite{moret}.
The adaptive version is a decision tree problem. Cicalese, Laber
and Saettler \cite{cls} consider worst and expected testing costs
together, and Bshouty and Makhoul \cite{bm} study minimum height for
binary tables. For binary test covers Damaschke compares deterministic
and randomized costs \cite{ratc} and studies how many rounds of
parallel tests suffice for optimal identification \cite{rounds}.
Ostonov and Moshkov \cite{om} compare the cost of a
test, the cost of distinguishing a row and decision tree complexity
in classes of decision tables. Here the object to be optimized is
the ratio for one family of permitted partitions as its menus and
prices vary. For the average comparison, a fixed design pays for
the entire selected set even when an initial segment happens to
identify the object.

In a binary table a set of coordinates identifying a particular
row is a teaching set \cite{gk}. The distinction between one-row
and global tests will also appear in the lattice setting. In
particular, when $L$ is the congruence lattice of an algebra, the
greatest element fixing $x$ is the syntactic congruence of the
singleton $\{x\}$ \cite[Lemma~5.2]{steinby}. A point moved by every
atom is then a disjunctive singleton in the terminology of
\cite[Definition~5.7]{steinby}. Requiring this of \emph{every} point
gives the no-singleton-classes property of Kaarli and Pixley
\cite{kp}. We relate these distinct quantifiers to the costs of
identification, and use the full family of atom supports to determine
the sharp ratios and budget bounds.

\section{Proof of the main theorem}\label{sec:proof}
\subsection{How many paths suffice?}
Say a test $\theta$ \emph{separates} an atom $a$ if $a\not\le\theta$.
Since $a\wedge\theta$ is then $0$, the test separates every distinct
pair in $a$. A set of tests separates $X$ if and only if it separates
each atom at least once. Indeed, each nonzero meet contains an atom.

For a correct tree let $P_x$ be the tests on the path taken by $x$.
If $x\in S_a$, take $y\ne x$ with $x\,a\,y$. Some test on $P_x$
must separate $x$ from $y$, since otherwise $y$ would follow the
same path. That test separates $a$. This observation will be used
without any assumption on the supports.

\begin{lemma}[Joining paths]\label{lem:paths}
Let an optimal tree have root test $\theta$ of price $p$, and set
$h=\theta\wedge\sigma$. Then
\begin{align}
 F&\le rQ-(r-1)p,\label{eq:root}\\
 F&\le p+\tau(h)(Q-p).\label{eq:root2}
\end{align}
If $h=\sigma$ then also $F\le r(Q-p)$.
\end{lemma}
\begin{proof}
Choose $r$ points as in \eqref{eq:tau} for $\sigma$. The union of
their paths separates all atoms. Counting the common root just once
gives \eqref{eq:root}. If the root separates no atom, it can be
discarded from that union, giving the last bound.

For \eqref{eq:root2}, include the root and choose points hitting
the moved sets of atoms below $h$. Those atoms are not separated
by the root, so the paths after the root separate all of them.
\end{proof}

The same argument gives a useful variation. If the root separates
no atom, take \emph{any} available test $\phi$ separating at least
one. Such a test exists. Add $\phi$ to the continuations of paths
for a set attaining $\tau(\phi\wedge\sigma)$. This gives
\begin{equation}\label{eq:reroot}
          F\le c_\phi+\tau(\phi\wedge\sigma)(Q-p).
\end{equation}
The new test is used in a fixed design. We have made no assertion
that the adaptive tree can change its root at no cost.

\lead{Upper bounds}
Equation~\eqref{eq:root} proves $F/Q\le r$, strictly if $r>1$.
Suppose $r,q\ge2$, prices are positive integers and $Q\le q$.
If $h=\sigma$, then $F\le r(q-1)$. If $h=0$, then $F\le p\le q\le r(q-1)$.
In the remaining case, $1\le\tau(h)\le k$, so
\[
 F\le p+\tau(h)(q-p)\le 1+k(q-1).
\]
For $k<r$ the last expression is at most $r(q-1)$ since $q\ge2$.
For $k=r$ it exceeds that number by one. If $r=1$, equality of
$F$ and $Q$ follows directly from \eqref{eq:root}. If $q=1$, at
most one test can be used and it must separate $X$. A single equality
test priced at $q$ attains the claimed maximum in both boundary cases.

At unit prices \eqref{eq:root2} applies when $h<\sigma$, and
\eqref{eq:reroot} applies otherwise. Both yield $F\le1+k(Q-1)$.
For $k=0$ the equality test alone attains $F=1$.

\subsection{How the first reply determines a second test}
Assume \eqref{eq:sat} for the rest of this section. For a
$\sigma$-class $B$ and a relation $u\le\sigma$, write $u|_B$ for
its restriction. Restrictions to $B$ preserve meets and joins below
$\sigma$. For joins this follows because a chain of steps in such
relations cannot leave $B$. Write $0_B$ for equality on $B$.

\begin{lemma}[Selecting a test from a reply]\label{lem:propagate}
Assume \eqref{eq:sat}. For $h\le\sigma$ and $x\in X$ put
\begin{equation}\label{eq:J}
 J_h(x)=\bigvee\{a\in\mathcal A:a\le h,\ x\notin S_a\},
\end{equation}
with empty join $0$. This test depends only on $B=[x]_\sigma$
and satisfies $J_h(x)|_B=0_B$. For each atom $a\le h$,
\[
                    a\le J_h(x)\quad\Longleftrightarrow\quad
                    x\notin S_a .
\]
\end{lemma}
\begin{proof}
By \eqref{eq:sat}, the atoms in the join are the same for all
$x\in B$, and each restricts to equality on $B$. So does their
join. Any atom below it fixes $x$. Conversely every atom below $h$
fixing $x$ appears in the join.
\end{proof}

\begin{lemma}[Forcing a test into every fixed design]\label{lem:tail}
Assume \eqref{eq:sat}. Let $0<h<\sigma$, choose an atom $b\not\le h$ and put
$D_x=b\vee J_h(x)$. Then for $B=[x]_\sigma$,
\[
 (h\wedge D_x)|_B=0_B,\qquad
 a\le D_x\ \Longleftrightarrow\ x\notin S_a
                       \quad\text{for every atom }a\le h.
\]
\end{lemma}
\begin{proof}
On $B$ the join defining $D_x$ restricts to $b|_B$ by
Lemma~\ref{lem:propagate}. Since $h\wedge b=0$, the first claim
follows. An atom below both $h$ and $D_x$ must therefore fix $x$.
Conversely, if $a\le h$ fixes $x$, it is below $J_h(x)\le D_x$.
\end{proof}

The restriction is important. The first conclusion concerns
the $\sigma$-class containing the observed $h$-class. It need not give the global identity
$h\wedge D_x=J_h(x)$, as Section~\ref{sec:comm} illustrates.

\subsection{Attaining the bounds}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Suppose $r\ge2$ and $q\ge2$. Offer the test $\sigma$ at price one
and each distinct $J_\sigma(x)\ne\sigma$ at price $q-1$.
Reading $\sigma$ reveals a class $B$. If $B$ is a singleton, stop.
Otherwise choose any representative $x\in B$. Since $J_\sigma(x)$
restricts to equality on $B$, it differs from $\sigma$ and is available.
Reading it finishes the search, so $Q\le q$.

The root separates no atom. Each remaining test separates precisely
the atoms moving its indexing point. Choosing enough such tests is
exactly the covering problem for $r$, so $F=r(q-1)$. Since $r\ge2$,
no single test separates $X$. Every correct tree has a path using
two distinct tests, whose total price is at least $q$. Thus $Q=q$.
Letting $q$ grow proves \eqref{eq:ratio} and gives the first
construction for \eqref{eq:budget}.

\Needspace{9\baselineskip}For the second construction let $q\ge2$ and $k\ge1$, allowing $r=1$. Choose $h<\sigma$
with $\tau(h)=k$, and pick an atom $b\not\le h$. Such an atom
exists by the definition of $\sigma$. Offer $h$ at price one and
the distinct $D_x$ of Lemma~\ref{lem:tail} at price $q-1$.
On receiving an $h$-class $A$, stop if it is a singleton. Otherwise
choose any $x\in A$ and query $D_x$. Since $A\subseteq [x]_\sigma$,
Lemma~\ref{lem:tail} ensures that $D_x$ separates $A$.
Every fixed design must include $h$ because all $D_x$ contain $b$.
Among atoms below $h$, the test $D_x$ separates exactly those
moving $x$. Thus $F=1+k(q-1)$. Also $Q=q$, since $h$ alone and
each $D_x$ alone fail and any two distinct tests cost at least $q$.

When $k=r$ this gives the extra unit in \eqref{eq:budget}. Taking
$q=2$ gives a unit-price menu with $Q=2$, $F=1+k$ for every $k\ge1$.
The upper bounds already proved settle the remaining cases.
\end{proof}

\lead{Real budgets}
If prices may be arbitrary positive reals, then for every $t>0$
the supremum of $F$ subject to $Q\le t$ is $rt$. Indeed, rescale
any menu by the factor $t/Q$ and use \eqref{eq:ratio}. When $r>1$
there is no maximum. Thus the price restriction in
\eqref{eq:budget} matters even if the budget itself is integral.

\subsection{The two parameters differ by at most one}
In fact $r-1\le k\le r$. Fix an atom $b$ and take $h$ maximal
among elements of $[0,\sigma]$ with $b\not\le h$. Choose $x\in S_b$
and set $B=[x]_\sigma$. If $a$ is an atom not below $h$, then
$b\le h\vee a$ by maximality. If $a$ fixed $x$, it would fix all of
$B$, so $(h\vee a)|_B=h|_B$. This would imply $b|_B\le h|_B$,
contradicting $h\wedge b=0$ and $x\in S_b$. Thus $x$ hits every
support still needed after choosing $\tau(h)$ points for $h$.
Hence $r\le k+1$.

\section{Sharpness and the role of symmetry}\label{sec:examples}
\subsection{Realizing set covers}
Let $U$ be a finite nonempty set and let $A_1,\ldots,A_m$ be nonempty
subsets covering it. Put
\[
 X=\{(i,z): 1\le i\le m,\ z\in\{0,1\}^{A_i}\}.
\]
For $D\subseteq U$ let $\theta_D$ relate two points in the same
block $i$ when their bits agree on $A_i\setminus D$. Then
\[
 \theta_D\wedge\theta_E=\theta_{D\cap E},\qquad
 \theta_D\circ\theta_E=\theta_D\vee\theta_E=\theta_{D\cup E}.
\]
Changes on the union can be made in two steps, first on $D$ and then
on $E$. The map $D\mapsto\theta_D$ is injective since each bit
occurs in at least one block. Adjoin $1$ if needed. All relations in
the resulting lattice commute. Its atoms are indexed by $U$, with the
atom for $u$ moving exactly the blocks $i$ with $u\in A_i$. Thus $r$
is the minimum size of a cover of $U$ by the $A_i$, and $k$ is the
largest such covering number of a proper subset of $U$, using the same
available sets.

This realizes integer set cover. A fractional substitution can change
the value substantially. For $U$ the family of $t$-subsets of
$\{1,\ldots,m\}$, $1\le t\le m$, let $A_i$ consist of those
containing $i$. Covering requires $m-t+1$ indices, whereas the minimum
total nonnegative weight giving each element coverage at least one is
$m/t$. Sum all covering inequalities for the lower bound and give
each index weight $1/t$ for the upper bound.

\begin{example}[The same supremum and different unit-price behavior]\label{ex:two}
For the two singleton sets $\{1\},\{2\}$ one obtains the opening
example with $(r,k)=(2,1)$. For $A_1=\{1,2\}$ and $A_2=\{3\}$,
one instead has $(r,k)=(2,2)$, since $\{1,3\}$ still needs both sets.
Offer only $\theta_{U\setminus\{j\}}$, $j=1,2,3$, each at price one.
Each reports the block and the indicated bit if present. Every test
is indispensable in a fixed design. Reading bit one first tells the
observer whether to ask for bit two or bit three. Thus $F=3$ and $Q=2$.
\end{example}

\subsection{A sharp bound on a prescribed menu}
An automorphism of a menu is a permutation of $X$ preserving each
test equivalence individually. It can rename replies but cannot
permute the tests. Suppose a group of such automorphisms has $s$
orbits. No lattice assumption is needed.

\begin{proposition}[Orbit bound]\label{prop:orbit}
If an optimal tree has first test of price $p$, then
\[
                         F\le p+s(Q-p).
\]
For unit prices and any integers $s\ge1$, $d\ge2$ there is a menu
with $s$ orbits under its full automorphism group, $Q=d$ and
$F=1+s(d-1)$.
\end{proposition}
\begin{proof}
The path of one representative identifies it. Its set of tests also
identifies every point in the same orbit, by applying the inverse
permutation to any proposed competitor. The union of one path per
orbit therefore separates $X$. Count the first test once.

Take the construction above with $s$ blocks. Each $A_i$ consists of
one common bit and $d-1$ private bits, disjoint from the private bits
of every other block. Offer one test per bit as in Example~\ref{ex:two}.
Each bit can be flipped in some block and forces its own test.
Thus every fixed design uses all $1+s(d-1)$ tests. In any block
all $d$ local bits must be read, and starting with the common bit
reveals the block and permits completion in $d$ tests. Independent bit
translations within blocks preserve every kernel. For $s>1$, the
kernel for a private bit has classes of size $2^{d-1}$ in its own
block and $2^d$ elsewhere, forcing that block to be invariant.
\end{proof}

\subsection{How restrictive is the support condition?}\label{sec:comm}
Two equivalence relations $a,b$ \emph{commute} if a two-step path
$x\,a\,y\,b\,z$ always admits a replacement $x\,b\,w\,a\,z$ and
conversely.

\lead{A sufficient condition}
Pairwise commutation of the atoms implies \eqref{eq:sat}.
Suppose $a$ fixes $x$ and $x\,b\,y$ for another atom $b$.
Take $z$ with $y\,a\,z$. Commutation gives $x\,a\,w\,b\,z$.
Since $w=x$, we have $y\,b\,z$. As $a\wedge b=0$, this forces
$z=y$. Thus $a$ fixes $y$ as well. The same is immediate for
an $a$-step. Following a chain of atom steps proves the claim.

\lead{Noncommuting atoms with a strict saving}
In the following notation each string lists a nonsingleton class,
and omitted points are fixed. On eight points put
\[
      a=12|34|56,\qquad b=23|45|61,\qquad c=78 .
\]
Take all eight joins of subsets of $\{a,b,c\}$ and adjoin $1$.
On the first six points $a$ and $b$ meet in equality and join to
the universal relation, since their pairs form a cycle. They generate
a four-element lattice there, independent of the two choices on
$\{7,8\}$. This gives a bounded sublattice with atoms $a,b,c$.
There is a path $1\,a\,2\,b\,3$ but no path in reverse order from
$1$ to $3$. Nevertheless $\sigma=123456|78$ and the supports are
the two blocks. We have $r=2$ and $\tau(a\vee c)=2$, hence $k=2$.
Offer $a\vee c,b\vee c,a\vee b$ at unit prices. Each is required
to separate the atom omitted from its join. After querying $a\vee c$,
use $b\vee c$ on the first block and $a\vee b$ on the second.
Thus $F=3$ and $Q=2$.

\lead{Why the restriction in Lemma~\ref{lem:tail} matters}
Take the first eight points of a ten-point set and put
\[
       a=12|34|56|78,\quad b=25|36|47|18,\quad H=1234|5678 .
\]
On these eight points $a<H$, $b\wedge H=0$, and $a\vee b$ is
universal by the alternating cycle. Thus $0,a,H,b,a\vee b$ form
a lattice. Allow either partition on the last two points
independently, then adjoin the global universal relation. Write $c$
for the atom merging only the last two points. The three atoms again
satisfy \eqref{eq:sat}. Take $h=H\vee c$ and $x=9$. Then $J_h(x)=a$
and $D_x=b\vee a$, so $h\wedge D_x=H>a$. On the last two points
the meet still restricts to equality, exactly as required.

\lead{Failure without a support hypothesis}
On three points let $L=\operatorname{Eq}(X)$. The three atoms each
merge one pair. Here $\sigma=1$, condition~\eqref{eq:sat} fails
and $r=2$. Yet $F=Q$ for every menu at all positive prices.
If the first nonconstant test is equality, it already separates.
Otherwise the two-point reply requires a test splitting that pair.
Together those two tests separate all three points. Thus the cost
of some path covers a fixed design, disproving any unrestricted
version of \eqref{eq:ratio}.

\lead{One menu at a time}
On the four rows $000,100,010,001$ the zero row forces all three
columns. On $000,100,110,111$ each column is still indispensable
for fixed identification, but asking first for the middle bit and
then one more bit suffices. Thus even at unit prices the sufficient
subsets of a menu alone do not determine $Q$.

\section{Changing the quantifiers or the cost criterion}\label{sec:criteria}
\subsection{A given menu with arbitrary prices}
Theorem~\ref{thm:main} permits the construction of a menu. To decide
equality for all prices on just one separating menu $M$, we give a
finite criterion using linear programming duality. No hypothesis on
a lattice is needed. Let $\mathcal D$ be the inclusion-minimal
separating subsets of $M$. In a \emph{reduced} tree, each internal
node has at least two possible replies given its history and has one
branch for each possible reply, with no other branches. For such a
correct tree $T$ let $\mathcal P_T$ be its root-to-leaf test sets.

\begin{proposition}[A criterion on test frequencies]\label{prop:lp}
For a specified menu, $F=Q$ for all positive prices if and only if
for each correct reduced tree $T$ there exist distributions $\mu$
on $\mathcal D$ and $\nu$ on $\mathcal P_T$ such that
\begin{equation}\label{eq:marginal}
 \Pr_{D\sim\mu}(j\in D)\le\Pr_{P\sim\nu}(j\in P)
                   \qquad(j\in M).
\end{equation}
Both distributions may depend on the tree.
\end{proposition}
\begin{proof}
For any nonnegative prices, \eqref{eq:marginal} implies
$F\le\mathbb E_\mu c(D)\le\mathbb E_\nu c(P)\le\max_P c(P)$,
where $c(S)=\sum_{j\in S}c_j$. Minimizing the last term over $T$
gives $F\le Q$. For the converse fix $T$ and consider the linear
program with free variable $z$
\[
 \max\{z:c\ge0,\ c(P)\le1\ (P\in\mathcal P_T),\
                     z\le c(D)\ (D\in\mathcal D)\}.
\]
All labels used by $T$ together separate $X$. Each of their prices
is at most one by the path constraints, so the optimum is bounded.
If $F=Q$ for every positive price vector, continuity
extends this equality to nonnegative prices since both optima are
over finite families. The displayed maximum is therefore at most one.
Its dual minimizes $\sum_P v_P$ over $v_P,u_D\ge0$ with
\[
 \sum_D u_D=1,\qquad \sum_{D\ni j}u_D\le\sum_{P\ni j}v_P\quad(j\in M).
\]
Strong duality gives a solution of value at most one. Increase any
path weight to bring the total to one if needed and take $\mu=u$,
$\nu=v$.
\end{proof}

This criterion may involve many trees. It separates a question about
one menu from the structural test in Theorem~\ref{thm:main}. For the
latter's universal price question one can equivalently offer all of
$L$ and vary prices. Any omitted tests can be priced above the sum of
the prices retained, making them irrelevant to either optimum.

\subsection{Zero-error randomized identification}
A randomized strategy is a distribution on correct deterministic
trees. Define $R$ as the minimum, over such distributions, of the
maximum over $x$ of the expected path cost on $x$. Thus $R\le Q\le F$.
The input is fixed before the random choices. The following result
holds for every bounded sublattice of $\operatorname{Eq}(X)$.

\begin{theorem}[Randomization and the atom menu]\label{thm:random}
Universal equality $R=F$ for unit-price menus is equivalent to
$r=1$, and also to universal equality for all positive prices.
More precisely, when there are at least two atoms, offer all atoms
and no other tests at unit cost. Then
\[
 F=Q=2,\qquad R=2-\max_{\pi\in\Delta(\mathcal A)}
                  \min_{x\in X}\sum_{a:\,x\notin S_a}\pi_a,
\]
where $\Delta$ denotes the probability simplex.
\end{theorem}
\begin{proof}
If $r=1$, one point moves under every atom. Its path in every correct
tree separates all atoms, hence costs at least $F$. This persists
after randomization.

Two different atoms meet in equality, and no single atom identifies
all inputs. For a first atom $a$, exactly the inputs outside $S_a$
can finish at cost one. All others require another test, and any
different atom suffices. Optimizing the first-test distribution proves
the formula. If $r>1$, there are at least two atoms and each input
is fixed by some atom, so even the uniform distribution yields $R<2$.
\end{proof}

In the opening two-box example the two atom tests alone have $R=3/2$
by symmetry. In that lattice every unit-price menu has $Q=F$.

\subsection{A fixed prior on a specified table}
Fix a separating menu $M$ and any full-support prior $p$ on $X$.
Let $E_p$ be the minimum expected price of a tree correct on all
inputs. A set of tests \emph{isolates} $x$ if no other row agrees
with it on that set. Write $\Delta(x,y)$ for the tests separating
$x$ and $y$, and $\mathcal C$ for the inclusion-minimal members of
$\{\Delta(x,y):x\ne y\}$.

\begin{theorem}[Local and global identification]\label{thm:average}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For the given $p$, $E_p=F$ for every positive price vector.
\item Every set of tests isolating one object identifies all objects.
\item For every $C\in\mathcal C$ and every $x\in X$ there is a $y$
with $\Delta(x,y)=C$.
\end{enumerate}
If they hold, $E_p=F$ for every prior and all positive prices.
\end{theorem}
\begin{proof}
An insufficient set misses a member of $\mathcal C$. Under (iii) it
therefore isolates no row, proving (ii). Under (ii) every path must
itself be a fixed design, proving (i) and the assertion for all priors.

If (iii) fails at $x,C$, put $J=M\setminus C$. Distinct rows agreeing
on $J$ differ on exactly $C$ by minimality, so $J$ isolates $x$.
Give tests in $J$ price one and those in $C$ price $W>|J|/p(x)$.
Every fixed design pays at least $W$. Read $J$ and, in any nonsingleton
fiber, read one chosen test in $C$. This finishes, since all distinct
rows there differ on that test. The expected price is at most
$|J|+(1-p(x))W<W$. This contradicts (i) with the original prior.
\end{proof}

Full support matters for the converse. On $\{00,01,10\}$ the row
$00$ forces both columns. A prior concentrated there gives $E_p=F$
for all prices, even though a single column isolates $10$.

\begin{corollary}\label{cor:allpoints}
On a bounded lattice, equality $E_p=F$ for a single full-support prior
and all separating menus and positive prices holds if and only if
every atom moves every point.
\end{corollary}
\begin{proof}
If all atoms move every point, each path is separating. Otherwise
an atom fixes a point and thus isolates it without separating $X$.
Apply Theorem~\ref{thm:average} to that atom together with the
equality test.
\end{proof}

For clarity, the greatest element of $L$ fixing $x$ exists for every such lattice. It is the join $\kappa_x$ of all relations fixing $x$,
since a chain of such steps cannot leave $x$. Thus a set of tests
isolates $x$ exactly when its meet is at most $\kappa_x$. The condition
$r=1$ is $\kappa_x=0$ for \emph{some} $x$. Corollary~\ref{cor:allpoints}
requires $\kappa_x=0$ for \emph{all} $x$. The chain of partitions
$0<12|3<1$ on three points distinguishes the conditions. Its atom
moves points $1$ and $2$ but fixes point $3$.

For example, let the object be an element of a finite group and each
test the value of a homomorphism. Every class of a given test is a
coset of its kernel. The same holds for any collection of tests by
taking the product map. Thus a collection isolating even one element
has trivial common kernel and separates the group. This gives
$E_p=R=Q=F$ for all positive prices and all priors. The teaching-set
property here is also a special case of the relative-base description
for group actions in X.~Li \cite[Theorem~3.3]{li}. Indeed, let
the group act by left translation on the disjoint union of the
coset spaces and query the identity coset in each space.

Table~\ref{tab:criteria} summarizes the universal comparisons.
\begin{table}[ht]
\centering\small
\caption{Equality on every separating menu of $L$. Only the first two
rows assume \eqref{eq:sat}. The prior $p$ has full support.}
\label{tab:criteria}
\begin{tabular}{@{}lll@{}}
\toprule
Cost comparison & Prices & Necessary and sufficient condition\\
\midrule
$Q=F$ & all positive & $r=1$\\
$Q=F$ & unit & $k\le 1$\\
$R=F$ & unit or all positive & $r=1$\\
$E_p=F$ & all positive & $S_a=X$ for every atom $a$\\
\bottomrule
\end{tabular}
\end{table}

\section{Binary tables}\label{sec:binary}
We now keep one menu fixed and ask what can be read off from its rows.
Let the objects be distinct rows of $S\subseteq\{0,1\}^m$, and let
the menu consist of the individual columns with positive prices.
We keep the column labels, even when two columns induce the same test.
Theorem~\ref{thm:average} and its proof apply unchanged to such menus.

\subsection{An affine characterization}
\begin{theorem}[Binary tables and average cost]\label{thm:affine}
Fix any full-support prior on the rows. Equality $E_p=F$ for all
positive column prices holds if and only if $S$ is a coset of a
linear subspace of $\mathbb F_2^m$.
\end{theorem}
\begin{proof}
In an affine table any difference of two rows can be added to every
row and stays in the table. This gives condition (iii) of
Theorem~\ref{thm:average}.

Conversely, in a binary table the support determines the entire
difference vector. By (iii), translation by the incidence vector of
every $C\in\mathcal C$ preserves $S$. Let $V$ be the span of these
vectors. For any $x\in S$ we have $x+V\subseteq S$. To reach any
$y\ne x$ in $S$, choose a minimal difference contained in
$\Delta(x,y)$ and translate $x$ by its incidence vector. The result
is in $S$ and agrees with $y$ on strictly more columns, losing no
previous agreement. Iterate to obtain $y\in x+V$.
\end{proof}

There is a related characterization in coding theory. Almost affine
codes have the property that every coordinate projection has image
size a power of the alphabet size. In the binary case these codes
are affine \cite{sa}. Theorem~\ref{thm:affine} instead tests whether
any projection having a singleton fiber is injective, and relates
that condition to the price of identification. The distinction
between the two projection conditions is visible on the six ternary
rows $00,01,11,12,22,20$. Each row has a neighbor differing in just
the first coordinate and one differing in just the second. Thus the
local criterion holds, but the full image size is six, which is
not a power of three.

\subsection{Worst-case equality for two-literal constraints}
Let $S_0$ be the solution set of a conjunction of clauses with at most
two Boolean literals each, with $|S_0|\ge2$. Delete constant columns
and retain a cheapest representative of each group of identical or
complementary columns. Call the resulting table $S\subseteq\{0,1\}^m$
and the retained prices $w_i>0$. The projection $S_0\to S$ is bijective.
A discarded test can be simulated for free or by its representative
with a possible flip of the reply. Conversely every retained test
was already available. Thus $F,Q,R,E_p$ are unchanged, with the prior
transported by the bijection.

Substitute constants and signed representatives in the formula,
simplify each clause and discard tautologies. No unit clause
remains since every retained column takes both values. In what
follows, neighbors, clauses and the full cube all refer to this
\emph{reduced} table. For instance, $S_0=\{00,11\}$ reduces to
the full one-dimensional cube.

Call a row a \emph{center} if flipping any one of its bits gives
another row. A formula is \emph{unate} if each variable occurs with
at most one polarity. We write $e_i$ for the $i$th unit vector.

\begin{lemma}\label{lem:isometric}
Every pair of rows can be connected inside $S$ by single-bit flips
along a shortest Hamming path. Every column is indispensable in a
fixed design. A set of columns isolates $x$ if and only if it contains
all $i$ for which $x+e_i\in S$.
\end{lemma}
\begin{proof}
The coordinatewise majority of three solutions is a solution. If two
literals were both false in the majority, each would be false on at
least two inputs, so some input would violate the clause.
If $x,y$ differ at $i$ and $j$, some row $z$ agrees with $x$ at one
of these positions and with $y$ at the other. Otherwise those columns
would be identical or complementary. The majority of $x,y,z$ agrees
with $x,y$ wherever they agree and is strictly closer to both than
their mutual distance. Induction gives the path.

Both values of each bit occur, so a path witnesses its indispensability.
Every neighbor of $x$ forces its flipped bit. For any competitor the
first step on a shortest path to it is one of those flips and already
distinguishes the two rows on that bit.
\end{proof}

The path assertion also follows from the two-literal case of
Gopalan et al.~\cite[Lemma~4.3 and proof of Lemma~4.9]{gop}.
After reduction, a nontrivial implication cycle would force equal
or complementary columns. Thus the solution graph is connected,
and distances in it are Hamming distances. The last assertion of
Lemma~\ref{lem:isometric} is the teaching-set property of isometric
classes \cite[Lemma~30]{doliwa}. In particular $F=\sum_i w_i$.
The next result concerns the worst path of a single tree.

\begin{theorem}[Two-literal criterion]\label{thm:twocnf}
For the reduced table the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Q=F$ for some positive prices.
\item $Q=F$ for every choice of positive prices.
\item There is a center.
\item The reduced two-literal formula is unate.
\end{enumerate}
If these fail, there is a strategy saving at least $\min_i w_i$
on every input. For any one positive price vector and any one
full-support prior, $E_p=F$ holds exactly when $S=\{0,1\}^m$.
\end{theorem}
\begin{proof}
A center forces all tests along its path, proving (iii) implies (ii),
which implies (i). In a unate formula assign the occurring literals
their true values, with other bits arbitrary. Each clause has two
true literals and survives any one flip. Conversely, both literals of
every clause must be true at a center, since a unique true literal
could be flipped. This proves (iii) equivalent to (iv).

If both polarities of $x_i$ occur, take clauses
$x_i\vee\ell_j$ and $\neg x_i\vee\ell_k$. Query $i$ first. One reply
forces $\ell_j$ and the other forces $\ell_k$. In each case omit
the forced bit and read the rest. This contradicts (i) and proves
the saving bound.

The average claim only uses the indispensability of all columns.
For a proper nonempty subset $S$, connectedness of the ambient cube
gives a row $x\in S$ with $x+e_i\notin S$. Leave $i$ until last and
skip it whenever the other columns identify the row. This saves at
least $p(x)w_i$ on average relative to $F=\sum_iw_i$. On the full
cube every row forces every column.
\end{proof}

After flipping column signs so that a center becomes the zero row,
the clauses forbid pairs of ones. The supports of the rows are
exactly the independent sets of the forbidden-pair graph, or the
cliques of its complement. Their single-flip graph is therefore a
simplex graph. This description agrees with the characterization by
a vertex incident with every edge class in a median graph
\cite[Theorem~3.2]{berge}.

\subsection{A sharp randomized comparison}
The equivalence between (i) and (iii) of Theorem~\ref{thm:twocnf} can fail outside
two-literal constraints. Even then a missing neighbor at each row
has a quantitative effect on randomized cost.

\begin{proposition}\label{prop:harmonic}
In any binary table with all $m\ge1$ columns indispensable, we have
$F=\sum_iw_i$. Also $R=F$ if and only if there is a center. In the
absence of a center,
\[
                R\le F-\eta,\qquad
                \eta=\left(\sum_{i=1}^m 1/w_i\right)^{-1}.
\]
For $S=\{0,1\}^3\setminus\{000,111\}$ this bound is exact for
all positive prices, although $Q=F$.
\end{proposition}
\begin{proof}
A center forces all tests even under randomization. Otherwise choose
the last bit $i$ with probability $\eta/w_i$, read the others and
omit the last bit whenever its value is determined. Every input has at least one
missing neighbor, hence saves at least $\eta$ in expectation.

In the six-row example each bit is indispensable. The rows form an
isometric six-cycle, and each row $x$ has exactly one missing flip
$i(x)$. There are two rows for each missing bit. Since four leaves
cannot identify six rows, some path asks all three bits. Thus $Q=F$.

Put mass $\eta/(2w_{i(x)})$ on row $x$. These masses sum to one.
Each row forces tests of its two flippable bits. In a reduced correct tree
a path of length two can save only the price of the missing flip.
If there are $a$ such leaves, then $2a+(6-a)\le8$ by extending
the tree to depth three. Hence $a\le2$, and the average saving under
this prior is at most $2\cdot\eta/2=\eta$. The same holds for any
mixture of trees. Its worst expected cost is at least its average
under this prior, hence at least $F-\eta$.
\end{proof}

\section{Finite checks}\label{sec:checks}
The Python code included in the source computes $F$ by subset enumeration and
$Q$ by recursion on candidate sets, independently of the formulas.

\lead{Lattices}
We retained all bounded sublattices satisfying \eqref{eq:sat}
on two to four labeled points and all fully commuting ones on five
and six. On six points we added all $60$ satisfying \eqref{eq:sat}
generated as bounded lattices by a noncommuting pair with meet $0$.
We count separating unit-price menus $M$ omitting $0,1$ once per lattice.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Objects & 2 & 3 & 4 & 5 & 6 & Total\\
\midrule
Retained lattices & 1 & 4 & 81 & 626 & $17\,637$ & $18\,349$\\
Pairs $(L,M)$ & 0 & 0 & 169 & 660 & $127\,820$ & $128\,649$\\
\bottomrule
\end{tabular}
\end{center}
We checked both constructions at $q=2,3,5$ when applicable.
Up to four points we also allowed each proper test to be absent or
cost one or two. For the eight- and ten-point examples, a separate
implementation checks closure, Lemma~\ref{lem:tail}, the unit-price
bound and the failure of the global identity on ten points.

\lead{Binary tables}
Among all $65\,535$ nonempty subsets of the four-dimensional cube,
the singleton-fiber and affine tests selected the same $307$ tables,
including singletons. With prior mass proportional to the integer
value of each row plus one, an average-cost recursion verified
equality at prices $(1,2,3,5)$ for affine tables and a strict gap
at constructed prices for every nonaffine table.

On four nonconstant columns, no two equal or complementary, a table
is two-literal exactly when every word consistent with all its pair
projections belongs to it. Each forbidden pair gives a clause.
Of $2\,153$ such tables, $809$ had a center. We checked clause signs
and optimal costs at unit prices and two unequal price vectors.
For the six-cycle we enumerated all reduced tree path profiles and
verified both bounds on $R$ with exact fractions for all $125$
price triples in $\{1,2,3,5,7\}^3$.

\clearpage

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\begingroup
\small
\setlength{\bibsep}{3pt}

\endgroup
\end{document}